\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{18334B}\definecolor{teal}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,pdfauthor={Daniel Cahill},pdftitle={A normal limit for permutation reservoirs}}
\newtheorem{thm}{Theorem}

\newcommand{\sect}[1]{\section*{\color{ink}#1}}
\newcommand{\E}{\mathbb E}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{teal}\textbf{Probabilistic combinatorics}\hfill 30 December 2026}\par
\vspace{4pt}\hrule\vspace{13pt}
{\raggedright\LARGE\bfseries\color{ink}A normal limit for permutation reservoirs\par}
\medskip\noindent Daniel Cahill
\begin{abstract}
We prove the asymptotic normality conjectured by Hiveley, Schneider and Zeilberger. A bijection for marked pairs of dry columns gives the generating-function recurrence directly on permutations. On the unit circle near one, the probability generating function differs from that of a Poisson variable of the same mean by at most $12|z-1|^2$, uniformly in the length. This yields the limit by characteristic functions.
\end{abstract}
\sect{1. The statistic and the marked bijection}
For a permutation $\pi$ of $m$ distinct heights, column $i$ is wet if there is a strictly higher column on each side. All other columns are dry. A reservoir is a maximal nonempty run of wet columns. Its bounding columns exist since both ends are dry. Let $R_m$ count reservoirs under the uniform law on permutations of $m$ ranks. Blecher and Knopfmacher \cite{BK} studied the expectation. He \cite{He} gives bijections for aggregate identities. Hiveley, Schneider and Zeilberger \cite{HSZ} derive a generating-function recurrence and give evidence through 28 moments.
\begin{thm}[{\cite[Remark 1]{HSZ}}]
For $m\ge3$ the variance is positive, and as $m\to\infty$,
\[
 \frac{R_m-\E R_m}{\sqrt{\operatorname{Var}R_m}}
 \ \Longrightarrow\ \mathcal N(0,1).
\]
\end{thm}
Use ranks $0,\ldots,m-1$. Write $A_m(z)=\sum_\pi z^{R_m(\pi)}$. Mark one gap between two adjacent dry columns and let $B_m(z)$ be the sum of the same weights over marked permutations. We claim
\[
 B_{n+1}(z)=2n A_n(z) \qquad(n\ge1).
\]
In an ascending marked pair $q<b$, every earlier rank must be below $q$, since $b$ is higher on the right. Conversely this condition makes both columns dry. Delete $q$ and lower all higher ranks by one. The taller neighbor $b$ preserves the existence of higher columns seen from elsewhere, and remains dry. Replacing two adjacent dry flags by one preserves the run count.

Conversely, take a permutation on $0,\ldots,n-1$ and any $q\in\{0,\ldots,n-1\}$. Find the first entry at least $q$, which exists since $q$ occurs. Raise every entry at least $q$ by one and insert $q$ just before that entry. This inverts deletion and marks an ascending pair. Reversal preserves the run count and accounts for the opposite orientation. The same argument applies to any weight depending only on the count.
\newpage
\sect{2. Normalization and variance}
Inserting a new minimum preserves every old wet flag. The new column is dry at an end and wet at every interior position. It starts an additional run exactly when inserted between dry columns. In particular two adjacent wet flanks already belong to a single run. Deleting the minimum recovers the shorter permutation and the insertion slot. This gives the recurrence of \cite[Theorem 1]{HSZ},
\[
 A_{n+2}(z)=(n+2) A_{n+1}(z)+2n(z-1)A_n(z)
\]
for $n\ge1$, with $A_1=1$, $A_2=2$. For any weight $w$, the correction uses $w(r+1)-w(r)$ in place of $(z-1)z^r$.

Index the probability generating functions from zero by
\[
 P_n(z)=\frac{A_{n+1}(z)}{(n+1)!},\qquad
 a_n=\frac{2n}{(n+2)(n+1)}.
\]
Then $P_0=P_1=1$ and for $n\ge0$,
\begin{equation}\label{rec}
 P_{n+2}=P_{n+1}+a_{n+1}(z-1)P_n .
\end{equation}
Let $\mu_n=\E R_{n+1}$, $F_n=\E[R_{n+1}(R_{n+1}-1)]$ and $V_n=F_n+\mu_n-\mu_n^2$. Apply the weighted recurrence to $r$ and $r(r-1)$ to obtain
\[
 \mu_{n+1}=\mu_n+a_n,\qquad F_{n+2}=F_{n+1}+2a_{n+1}\mu_n.
\]
The first equality also holds at $n=0$. Consequently, for $D_n=\mu_n-V_n$,
\begin{equation}\label{def}
 D_{n+2}-D_{n+1}=a_{n+1}^2+2a_{n+1}a_n.
\end{equation}
Here $D_0=D_1=0$. The right side lies between zero and
\[
 \frac{12}{(n+1)(n+2)}=12\left(\frac1{n+1}-\frac1{n+2}\right),
\]
since $a_{n+1}\le2/(n+2)$ and $a_n\le2/(n+1)$. Thus $0\le D_n\le12$. Also $a_n\ge1/(n+1)$ for $n\ge2$, so both $\mu_n$ and $V_n$ tend to infinity. Finally $a_n\le1/3$ for all integer $n\ge0$ since $(n-1)(n-2)\ge0$. Equation~\eqref{def} gives
\[
 V_{n+2}-V_{n+1}=a_{n+1}(1-a_{n+1}-2a_n)\ge0,
\]
and $V_2=2/9$. This proves positivity for all lengths in the theorem.
\newpage
\sect{3. A uniform estimate on the unit circle}
Suppose $|z|=1$ and $|z-1|\le1$. Write $q=z-1$. We have $|P_n(z)|\le1$, and \eqref{rec} shows $|P_{n+1}-P_n|\le a_n|q|$ including $n=0$. Put $w=a_{n+1}q$. Then
\[
 P_{n+2}-e^wP_{n+1}=w(P_n-P_{n+1})-(e^w-1-w)P_{n+1}.
\]
Since $|w|\le1$, the exponential series gives $|e^w-1-w|\le|w|^2$. The absolute error in this step is at most
$(a_{n+1}a_n+a_{n+1}^2)|q|^2$. Moreover $|e^w|\le1$ because $\Re q\le0$. Comparing to $e^{\mu_{n+2}q}=e^w e^{\mu_{n+1}q}$ and summing the errors from $P_1=1$ gives, by \eqref{def},
\begin{equation}\label{poisson}
 |P_n(z)-e^{\mu_n(z-1)}|\le12|z-1|^2.
\end{equation}

Fix real $t$ and set $u_n=it/\sqrt{V_n}$, $z_n=e^{u_n}$ for $n\ge2$. Then $u_n\to0$ and \eqref{poisson} applies eventually. The characteristic function of the standardized count at length $n+1$ is $e^{-\mu_n u_n}P_n(z_n)$. It differs by $o(1)$ from
\[
 \exp\!\left(\mu_n(e^{u_n}-1-u_n)\right).
\]
Replacing $\mu_n$ by $V_n$ in the exponent costs at most $12|e^{u_n}-1-u_n|=o(1)$. The quadratic term is $V_n u_n^2/2=-t^2/2$. The absolute remainder is bounded by $V_n|u_n|^3 e^{|u_n|}=t^2 |u_n| e^{|u_n|}\to0$. Thus the characteristic functions converge pointwise to $e^{-t^2/2}$. The continuity theorem of L\'evy gives weak convergence to the standard Gaussian.\hfill$\square$

\medskip
\noindent\textbf{Formal scope.} The Lean theorem \texttt{Reservoir.conjecture} uses the weak topology on probability measures. The law at each length $m\ge3$ gives mass $1/m!$ per permutation at its standardized run count, adding masses at equal values. The proof uses Mathlib's L\'evy theorem \cite{ML}. No quantitative normal approximation or convergence of all moments is claimed here.

\begingroup\small

\noindent\textbf{Contributions.} Daniel Cahill directed the research. OpenAI's ChatGPT and Codex developed the argument, formalization and exposition. No external peer review or priority claim is implied.
\endgroup
\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.

\begin{thebibliography}{9}
\bibitem{BK} A. Blecher and A. Knopfmacher, \href{https://doi.org/10.47443/dml.2026.111}{Reservoirs in Permutations}, \emph{Discrete Math. Lett.} \textbf{18} (2026), 28--33.
\bibitem{He} Z. He, \href{https://worldresearchstate.com/research/papers/WRS-P007699/v/1/}{Two marked bijections for permutation reservoirs}, WRS-P007699, version 1.
\bibitem{HSZ} A. Hiveley, C. Schneider and D. Zeilberger, \href{https://arxiv.org/abs/2612.43688v1}{Counting Reservoirs in Permutations}, arXiv:2612.43688v1 (2026), Theorem 1 and Remark 1.
\bibitem{ML} Mathlib contributors, \href{https://github.com/leanprover-community/mathlib4/blob/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib/MeasureTheory/Measure/LevyConvergence.lean}{L\'evy's continuity theorem}, Mathlib revision \texttt{58f6e1abecd1}.
\end{thebibliography}
\end{document}